\documentclass[11pt,a4paper]{article}

\ifdefined\pdftrailerid\pdftrailerid{}\fi

\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs}
\usepackage{array}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype,enumitem,xcolor,fancyhdr}
\definecolor{ink}{HTML}{173D56}
\definecolor{cite}{HTML}{185C66}
\usepackage[colorlinks,linkcolor=ink,citecolor=cite,urlcolor=cite]{hyperref}
\setlist[enumerate,1]{label=\textup{(\alph*)},leftmargin=2em}
\setlist[itemize]{leftmargin=1.5em}
\hypersetup{pdfauthor={Tae Coshida},pdftitle={Torsion realization in fixed dimension}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\newtheorem{remark}[theorem]{Remark}

\newcommand{\F}{\mathbb{F}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\Q}{\mathbb{Q}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\E}{\mathbb{E}}
\newcommand{\Prob}{\mathbb{P}}
\DeclareMathOperator{\Tor}{Tor}
\DeclareMathOperator{\coker}{coker}
\DeclareMathOperator{\rank}{rank}
\DeclareMathOperator{\im}{im}

\begin{document}
\thispagestyle{plain}
\begin{center}
{\LARGE\bfseries\color{ink} Nonexistence of a Universal Asymptotic Constant for Torsion Realization in Fixed Dimension\par}
\medskip
{\large Tae Coshida\par}
{\small Independent Researcher\par}
{\small ORCID: \href{https://orcid.org/0009-0005-8592-8389}{0009-0005-8592-8389}\par}
\medskip
{\small Version 2 \quad$\cdot$\quad 28 December 2026 \quad$\cdot$\quad Preprint}
\end{center}

\begin{abstract}
Let $T_d(G)$ be the least number of vertices needed to realize a finite abelian
group $G$ as the torsion subgroup of $H_{d-1}$ of a simplicial $d$-complex.
For each fixed $d\ge6$ the ratio $T_d(G)/(\log_2|G|)^{1/d}$ has no limit as
$|G|\to\infty$. The conclusion persists for rational $d$-trees. We compare
maximizers in Kalai's enumeration with elementary abelian $2$-groups.
The borderline dimension $6$ uses a rank bound of $1271/4000$ times the
number of columns, valid over every field for a class of sparse integral
matrices. In contrast, along the direct powers of each fixed nontrivial
group both normalized vertex counts converge. We give variational formulas
for these limits by packing complexes at a common vertex.
\end{abstract}
\section{The fixed-dimension question}
Let $d\ge2$. Write $T_d(G)$ for the least number $n$ of vertices of a finite
$d$-dimensional simplicial complex $X$ with $\Tor H_{d-1}(X;\Z)\cong G$.
Write $T_d^*(G)$ for the same minimum over rational $d$-trees. These have the
full $(d-1)$-skeleton and exactly $R_n=\binom{n-1}d$ top faces with
rationally independent boundaries. Equivalently, among $d$-complexes with
that skeleton they have vanishing reduced rational homology.
We use base-two logarithms and finite abelian groups throughout.

Newman~\cite[Theorem~1]{Newman2017} proved $T_d(G)=\Theta_d((\log|G|)^{1/d})$
for $G\ne0$. His Question~2 concerns exact realization by rationally acyclic
complexes. For the full-skeleton version the corresponding upper bound is
given in \cite[Theorem~1]{unsigned} and \cite[Corollary~1.6]{CoshidaV3}.
For growing $d$, both minima have the same first-order asymptotics, uniformly
in $G\ne0$ \cite[Theorem~1.7]{CoshidaV3}. For fixed $d$, Coshida
\cite[\S8]{CoshidaV3} asks whether the normalized unrestricted minimum
converges. We obtain the following separation.
\begin{theorem}[Nonexistence of a universal limit]\label{thm:F1}
For every fixed integer $d \ge 6$, neither
\[
  \frac{T_d(G)}{(\log |G|)^{1/d}} \qquad\text{nor}\qquad \frac{T_d^*(G)}{(\log |G|)^{1/d}}
\]
has a limit over all nontrivial finite abelian groups $G$ as $|G| \to \infty$. That is, for both $V = T_d$ and $V = T_d^*$,
\[
  \liminf_{|G| \to \infty} \frac{V(G)}{(\log |G|)^{1/d}}
  \;<\;
  \limsup_{|G| \to \infty} \frac{V(G)}{(\log |G|)^{1/d}}.
\]
\end{theorem}

The proof uses the loss of rank of an integral boundary matrix on reduction
modulo $2$. Pairwise intersections of column supports control this loss,
even when the number of faces containing a given ridge varies widely.
\begin{theorem}[Sparse matrix rank lower bound]\label{thm:F3}
Fix an integer $s\ge7$. Let $M$ be a matrix over $\Z$ with $N \ge 1$ rationally independent columns and entries in $\{-1,0,1\}$. Suppose that every column of $M$ contains at most $s$ nonzero entries and that the supports of any two distinct columns intersect in at most one row. Then for every field $\F$,
\[
  \rank_{\F}(M) \ge \alpha_s N,
\]
where $\alpha_7 = \frac{1271}{4000} = 0.31775$, $\alpha_8 = \frac{76627}{291720}$, $\alpha_9 = \frac{1}{5}$, $\alpha_{10} = \frac{2}{11}$, and $\alpha_s = 0$ for $s \ge 11$.
\end{theorem}

For a weight bound below seven one may simply take $s=7$.
The value zero for $s\ge11$ records that no rank estimate is needed there.
We make no optimality claim for these constants.

The ordering argument in Section~\ref{sec:F3} is closely related to the
disjoint recovery sets of Tamo and Barg~\cite[Theorem~1.2 and Lemma~2.1]{TB}.
If every coordinate has $t$ disjoint recovery sets of size $r$, their rate
bound is $\prod_{j=1}^t(1+1/(jr))^{-1}$. Here the rows through a column
supply disjoint sets after that column is removed. Both their sizes and
their number can vary. Even a lower bound on the number of sets is absent
apart from nonvanishing of a column. Our proof combines a row average with
an estimate on selected rows and an induction that preserves rational
independence. Compare the different recovery profiles of
\cite{BT} and the constant row and column weights for strict availability
in \cite{BK}. The topological conclusion only needs the bound in
characteristic two.

The oscillation in Theorem~\ref{thm:F1} disappears along powers of one group.
The following application of R\"odl's packing theorem gives the precise
limit in terms of finite examples.
\begin{proposition}[Packing limits]\label{prop:F2}
Fix $d \ge 2$. Let $M_d(n) = \max_X \log |\Tor H_{d-1}(X;\Z)|$, where $X$ ranges over the $d$-dimensional complexes on $n$ vertices.
\begin{enumerate}
  \item Writing $R_n = \binom{n-1}{d}$, the limit
  \[
    \lim_{n \to \infty} \frac{M_d(n)}{R_n} = \mu_d := \sup_{v \ge d+1} \frac{M_d(v)}{R_v}
  \]
  exists and satisfies $L_d \le \mu_d \le \frac{1}{2}\log(d+1)$, where $L_d = \frac{1}{2}\log((d+1)/e)$.
  \item For every fixed nontrivial finite abelian group $H$ and either $V = T_d$ or $V = T_d^*$, define
  \[
    \gamma_V(H) := \sup_{r \ge 1} \frac{r \log |H|}{R_{V(H^r)}}.
  \]
  Then $0 < \gamma_V(H) \le \mu_d < \infty$, and along the direct-power sequence $H^r$,
  \[
    \lim_{r \to \infty} \frac{V(H^r)}{(r \log |H|)^{1/d}} = \left(\frac{d!}{\gamma_V(H)}\right)^{1/d}.
  \]
\end{enumerate}
\end{proposition}

For both minima the lower limit over all groups equals the infimum
of these direct-power limits. We give the short deduction in
Section~\ref{sec:F2}. Thus the fastest asymptotic rate can be
approached by powers of a single group chosen to a prescribed
accuracy. No group attaining that rate is assumed to exist.

The separation is proved in Section~\ref{sec:F1} independently of packing.
Section~\ref{sec:F2} then gives two fixed groups whose sequences of powers
have distinct limits. Our separation argument does not decide dimensions $2$ through $5$.
\section{Torsion and cycle coordinates}\label{sec:prelim}

Label the vertices $[n]=\{0,\ldots,n-1\}$. Throughout, fix an integer $d \ge 2$ and let $n \ge d+1$. Denote
\[
  R_n = \binom{n-1}{d}, \qquad B_n = \binom{n-2}{d}, \qquad F_n = \binom{n}{d+1},
\]
and let
\[
  M_d(n) = \max_{\substack{\dim X = d \\ |V(X)| = n}} \log |\Tor H_{d-1}(X;\Z)|.
\]
Here $X$ ranges over all finite simplicial complexes on $n$ vertices of dimension $d$. Since we always take $d \ge 2$, reduced and unreduced homology agree in degree $d-1$.

\subsection{Cycle coordinates and Smith normal form}

\begin{lemma}[Exact torsion identity and rational-tree reduction]\label{lem:snf}
Let $X$ be a finite $d$-dimensional simplicial complex on $n$ vertices ($d \ge 2$), and let $\partial_d : C_d(X;\Z) \to C_{d-1}(X;\Z)$ be its top boundary map.
\begin{enumerate}
  \item $\Tor H_{d-1}(X;\Z) \cong \Tor(\coker \partial_d)$.
  \item For every prime $p$, the number of nontrivial $p$-primary cyclic summands of $\Tor H_{d-1}(X;\Z)$ (i.e., $\dim_{\F_p}(\Tor H_{d-1}(X;\Z) \otimes_\Z \F_p)$) equals $\rank_\Q(\partial_d) - \rank_{\F_p}(\partial_d)$.
  \item The maximum $M_d(n)$ is attained on a rational $d$-tree on $[n]$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Since $H_{d-1}(X;\Z) = Z_{d-1}/B_{d-1}$ and $\coker \partial_d = C_{d-1}/B_{d-1}$, the quotient satisfies
\[
  \coker(\partial_d) / H_{d-1}(X;\Z) \cong C_{d-1}/Z_{d-1} \cong B_{d-2} \subseteq C_{d-2}.
\]
Because $C_{d-2}$ is a free abelian group, so is its subgroup $B_{d-2}$. Hence the short exact sequence $0 \to H_{d-1}(X;\Z) \to \coker\partial_d \to B_{d-2} \to 0$ splits, giving $\coker\partial_d \cong H_{d-1}(X;\Z) \oplus B_{d-2}$ and therefore $\Tor(\coker\partial_d) \cong \Tor H_{d-1}(X;\Z)$.

(b) Let $\operatorname{diag}(d_1, \dots, d_\rho, 0, \dots, 0)$ be the Smith normal form of the integer matrix of $\partial_d$, where $\rho = \rank_\Q(\partial_d)$ and $d_1, \dots, d_\rho$ are positive integers with $d_1 \mid d_2 \mid \dots \mid d_\rho$. Then $\Tor(\coker\partial_d) \cong \bigoplus_{i=1}^\rho \Z/d_i\Z$. Reducing modulo a prime $p$, the number of nonzero diagonal entries is $\rank_{\F_p}(\partial_d) = \#\{i : p \nmid d_i\}$. Thus the number of indices $i$ with $p \mid d_i$—which is the number of $p$-primary cyclic summands of $\Tor H_{d-1}(X;\Z)$—equals $\rho - \rank_{\F_p}(\partial_d)$.

(c) This is the reduction noted by Newman~\cite{Newman2017} after Question~3. Completing the $(d-1)$-skeleton of $X$ does not change $C_d$ or $\im\partial_d$ inside the old $C_{d-1}$, nor does it change $\Tor(\coker\partial_d)$ since the added chains are free generators in $C_{d-1}$ outside $\im\partial_d$. Retaining a maximal $\Q$-linearly independent subset $S_0$ of columns of $\partial_d$ replaces the lattice $\im\partial_d$ by a finite-index sublattice $\Lambda_0 \subseteq \im\partial_d$, which can only increase the torsion order (since the quotient $Z_{d-1}^{\mathrm{sat}}/\Lambda_0$ surjects onto $Z_{d-1}^{\mathrm{sat}}/\im\partial_d$ where $Z_{d-1}^{\mathrm{sat}}$ is the saturation of $\im\partial_d$ in $C_{d-1}$). Finally, extending $S_0$ to a basis of the rational $(d-1)$-cycle space $Z_{d-1} \otimes \Q$ (which has dimension $R_n = \binom{n-1}{d}$) by adding $d$-simplex boundaries preserves an injection of the existing torsion subgroup, because the added vectors are linearly independent modulo $\Q \cdot \Lambda_0$. The resulting complex is a rational $d$-tree with torsion order at least $|\Tor H_{d-1}(X;\Z)|$.
\end{proof}

\subsection{Kalai's formula and the maximal torsion lower bound}

Kalai's higher-dimensional Cayley formula~\cite{Kalai1983} states that
\begin{equation}\label{eq:kalai}
  \sum_{X} |\widetilde{H}_{d-1}(X;\Z)|^2 = n^{B_n},
\end{equation}
where the sum ranges over all rational $d$-trees $X$ on $[n]$ and $B_n = \binom{n-2}{d}$ (see also~\cite{LP2018}). We give the derivation. Fix root $0$ and identify $(d-1)$-cycles of the complete $(d-1)$-skeleton with $\Z^{\binom{[n]\setminus\{0\}}{d}}$ (rank $R_n$) by projection onto faces avoiding $0$. Indeed each such face $\sigma$ lifts to the cycle $\partial[0,\sigma]$. A cycle supported on faces through $0$ is zero, since the coefficient of each $[0,\tau]$ can be read off from its boundary at $\tau$.  In these coordinates, the boundary matrix of the complete $d$-skeleton is $[I_{R_n} \;\; P]$, where $P$ is the oriented boundary matrix of nonroot $d$-faces. On the exterior algebra $\bigwedge^\bullet \R^{n-1}$, $P$ acts as contraction $\iota_{\mathbf{1}}$ by the all-ones vector $\mathbf{1}$, mapping degree $d+1$ to degree $d$, and $P^\top$ is exterior multiplication $\mathbf{1} \wedge (-)$. Decomposing $\R^{n-1} = \R\mathbf{1} \oplus \mathbf{1}^\perp$ yields
\[
  PP^\top = (n-1)\,\mathrm{id} \quad\text{on }\textstyle\bigwedge^d(\mathbf{1}^\perp)
  \qquad\text{and}\qquad
  PP^\top = 0 \quad\text{on }\mathbf{1} \wedge \textstyle\bigwedge^{d-1}(\mathbf{1}^\perp).
\]
Since $\dim \bigwedge^d(\mathbf{1}^\perp) = \binom{n-2}{d} = B_n$, the Cauchy--Binet formula yields
\[
  \sum_{\substack{S \subseteq \binom{[n]}{d+1} \\ |S| = R_n}} (\det [I\; P]_S)^2 = \det(I_{R_n} + PP^\top) = n^{B_n}.
\]
The nonzero maximal minors correspond precisely to the rational $d$-trees on $[n]$, and their absolute values equal $|\widetilde{H}_{d-1}(X;\Z)|$.

\begin{lemma}[Sandwich bound and lower density $L_d$]\label{lem:kalai-lb}
For all $d \ge 2$ and $n \ge d+1$,
\begin{equation}\label{eq:sandwich}
  \frac{1}{2}\!\left[B_n \log n - \log \binom{F_n}{R_n}\right]
  \;\le\; M_d(n) \;\le\; \frac{1}{2} B_n \log n
  \qquad\text{and}\qquad
  \frac{M_d(n)}{R_n} \;\le\; \frac{1}{2}\log(d+1).
\end{equation}
Consequently, for every fixed $d \ge 2$,
\begin{equation}\label{eq:Ld}
  \liminf_{n \to \infty} \frac{M_d(n)}{R_n} \;\ge\; L_d := \frac{1}{2}\log\!\left(\frac{d+1}{e}\right).
\end{equation}
\end{lemma}

\begin{proof}
The total number of rational $d$-trees on $[n]$ is at most $\binom{F_n}{R_n}$. Thus~\eqref{eq:kalai} gives
\[
  2^{2M_d(n)} \le n^{B_n} \le \binom{F_n}{R_n}\, 2^{2M_d(n)}.
\]
Taking base-$2$ logarithms and dividing by $2$ yields the first inequality in~\eqref{eq:sandwich}. For the Hadamard upper bound, the matrix $[I\; P]_S$ of any rational $d$-tree has $R_n$ columns, each with at most $d+1$ nonzero entries (all $\pm 1$), hence Euclidean norm at most $\sqrt{d+1}$. By Hadamard's inequality, $|\det [I\; P]_S| \le (d+1)^{R_n/2}$, giving $M_d(n)/R_n \le \frac{1}{2}\log(d+1)$.

For~\eqref{eq:Ld}, use the elementary estimate $\binom{F_n}{R_n} \le (e F_n / R_n)^{R_n} = (e n / (d+1))^{R_n}$, since $F_n/R_n = n/(d+1)$. Substituting into~\eqref{eq:sandwich} and noting that $B_n/R_n = 1 - d/(n-1)$ gives
\[
  \frac{M_d(n)}{R_n}
  \ge \frac{1}{2}\!\left[\left(1 - \frac{d}{n-1}\right)\log n - \log n + \log\!\left(\frac{d+1}{e}\right)\right]
  = \frac{1}{2}\log\!\left(\frac{d+1}{e}\right) - \frac{d\log n}{2(n-1)}.
\]
Letting $n \to \infty$ at fixed $d$ gives~\eqref{eq:Ld}.
\end{proof}

\begin{remark}
The same lower constant, after changing logarithm bases and using
$\binom nd/R_n\to1$, occurs for the limit in probability of the normalized
log torsion of a determinantal hypertree~\cite[Theorem~1]{Meszaros2025}.
The maximum could be larger. In fact the improved counting bound
of Linial and Peled~\cite[Theorem~1.7]{LP2018} would also improve our
elementary lower bound for fixed $d$. We only need the elementary version.
In the range $\delta n\le d\le(1-\delta)n$ for fixed $0<\delta<1/2$,
\eqref{eq:sandwich} gives $M_d(n)=\frac12 B_n\log n+O_\delta(B_n)$
since $\log\binom{F_n}{R_n}\le F_n=O_\delta(B_n)$. This is a direct
consequence of Kalai's formula.
\end{remark}

\subsection{Finiteness of the minima}
For clarity, a construction without a size bound suffices here.
Fix $d-2$ nonroot vertices $S$. Use only coordinates $S\cup\{x,y\}$
with $x,y$ outside $S$ and the root, writing $xy=-yx$ for their oriented
generators. Include the full lower skeleton and kill every unused coordinate
by its root face. A face $S\cup\{x,y,z\}$ imposes $xy+yz=xz$, with unused
terms read as zero, by the boundary formula. Order $S$ first among nonroot
vertices.

No quantitative bound is needed on the number of fresh vertices. For a cyclic factor of order $m\ge2$ start with a single generator on a
fresh pair. To copy $xy$ to a fresh pair $uv$, introduce private vertices
$a,b$ and use the consecutive pairs in
\[
 xy,\quad ay,\quad ab,\quad ub,\quad uv.
\]
Each successive equality uses the triangle on the union, with the chord
$xa,yb,au$ or $bv$ inactive. To add two stored values, copy them to
$uv,vw$ on three new vertices and use their triangle to define $uw$.
Each copy has private internal vertices, so its chords stay inactive,
even if the inputs agree. These triangles are distinct and each defines
one new generator by a unit substitution. Compute $m$ times the initial
value by repeated addition, then kill the result with its root face.
This adds precisely the relation $m$ times the generator equals zero.
Use disjoint fresh vertices for different factors. The resulting square
presentation reduces by integral pivots to the prescribed diagonal and
unit entries, hence gives a rational tree. This proves finiteness without
using any quantitative realization theorem.
\section{Rank in arbitrary characteristic}\label{sec:F3}
We now prove Theorem~\ref{thm:F3} over an arbitrary field $\F$. Since $1$ and $-1$ remain nonzero, the supports are unchanged in every characteristic. Observe that every matrix $M$ satisfying the hypotheses of Theorem~\ref{thm:F3} can first be restricted to an $N \times N$ submatrix $A$ that is nonsingular over $\Q$. Restricting to a subset of rows preserves the maximum column weight $s$, the pairwise column-support overlap bound ($\le 1$), and the fact that all entries lie in $\{-1,0,1\}$, while only possibly decreasing $\rank_\F$. Thus it suffices to prove $\rank_\F(A) \ge \alpha_s N$ for every $N \times N$ matrix $A$ with entries in $\{-1,0,1\}$, $\det_\Q(A) \neq 0$, column weight at most $s$, and pairwise column-support intersection at most $1$.

\subsection{Auxiliary functions and monotonicity}

For integers $t \ge 1$ and $r \ge 1$, define
\begin{equation}\label{eq:ft}
  f_t(r) := \int_0^1 \bigl[1 - (1 - x^{t-1})^r\bigr]\,dx,
\end{equation}
and for an integer $s \ge 1$, define
\begin{equation}\label{eq:gs}
  g_s(t) := \frac{t}{s}\, f_t(s).
\end{equation}

\begin{lemma}[Properties of $f_t$ and $g_s$]\label{lem:fg}
Let $t, r, s \ge 1$ be integers.
\begin{enumerate}
  \item $f_t(r) = 1 - \prod_{i=1}^r \frac{(t-1)i}{1 + (t-1)i}$ (in particular $f_1(r) = 1$ for all $r \ge 1$).
  \item For each fixed $t \ge 1$, the map $r \mapsto f_t(r)$ is nondecreasing and discrete-concave on $\{1,2,\dots\}$, i.e., $f_t(r+1) - f_t(r)$ is nonincreasing in $r$.
  \item For each fixed $s \ge 1$, the map $t \mapsto g_s(t)$ is nondecreasing on $\{1,2,\dots\}$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) For $t=1$ each factor is zero. Otherwise put $a=1/(t-1)$
and substitute $u=x^{t-1}$. Integration by parts gives
\[
 1-f_t(r)=a\int_0^1u^{a-1}(1-u)^r\,du
 =\frac{r}{a+r}\left(a\int_0^1u^{a-1}(1-u)^{r-1}\,du\right).
\]
The integral with the prefactor $a$ is one at exponent zero. Iteration
gives the product.

(b) The forward difference of the integrand is
$x^{t-1}(1-x^{t-1})^r$, nonnegative and nonincreasing in $r$.

(c) For $t>1$, the same substitution gives
\[
 t f_t(s)=(1+a)\int_0^1 u^a\sum_{j=0}^{s-1}(1-u)^j\,du
 =\E\sum_{j=0}^{s-1}(1-U^{1/(1+a)})^j
\]
for $U$ uniform on $[0,1]$. As $t$ increases, $a$ decreases and
$U^{1/(1+a)}$ decreases weakly. This proves monotonicity, including
$s=1$. At the first step $f_1(s)=1\le 2s/(s+1)=2f_2(s)$.
\end{proof}
\subsection{Random-priority pivot estimate and chord bound}

\begin{lemma}[Pivot rank lower bound]\label{lem:pivot}
Let $s\ge2$ be an integer and $B$ be a matrix over a field $\F$ whose columns have weight at most $s$ and pairwise support overlap at most $1$, with weights computed in $\F$. Denote the row weights of $B$ by $t_1, \dots, t_m$ (ignoring zero rows). Then
\begin{equation}\label{eq:pivot-sum}
  \rank_\F(B) \ge \sum_{i=1}^m g_s(t_i).
\end{equation}
Moreover, let $\mathcal{R}_0$ be any subset of nonzero rows of $B$, let $L$ be the set of columns meeting $\mathcal{R}_0$ (with $\ell = |L| \ge 1$), let $J = \sum_{i \in \mathcal{R}_0} t_i$ be the total number of nonzeros in $\mathcal{R}_0$, and suppose $t_i \le t$ for all $i \in \mathcal{R}_0$. Then the submatrix $B[\mathcal{R}_0, L]$ satisfies
\begin{equation}\label{eq:chord}
  \rank_\F(B[\mathcal{R}_0, L]) \ge \ell\, C_{t,s}(J/\ell),
  \qquad\text{where}\quad
  C_{t,s}(x) := \frac{1}{t} + (x-1)\,\frac{f_t(s) - 1/t}{s-1}.
\end{equation}
\end{lemma}

\begin{proof}
Assign independent $\mathrm{Unif}[0,1]$ priorities $U_j$ to the columns $j$ of $B$. Call a column $j$ a \emph{pivot} if there exists at least one row $i$ incident to $j$ such that $U_j > U_{j'}$ for all other columns $j' \neq j$ incident to $i$. For each pivot column $j$, select one such row $i(j)$. These rows are distinct since each has a unique maximum almost surely. Ordering the pivot columns and their selected rows by increasing priority $U_j$ produces a square submatrix that is lower triangular with nonzero diagonal entries (since each entry $B_{i(j), j}$ is nonzero in $\F$, and every column $j'$ with $U_{j'} > U_{j}$ has $B_{i(j), j'} = 0$). Hence $\rank_\F(B)$ is at least the number of pivot columns. Taking expectations gives
\[
  \rank_\F(B) \ge \sum_j \Prob(j \text{ is a pivot}).
\]

Fix a column $j$, let $I(j)$ be the set of rows incident to $j$, and put $r_j = |I(j)| \le s$. With the empty comparison taken as true, conditional on $U_j=x$, the events $E_i = \{\max_{j' \in \mathrm{supp}(i)\setminus\{j\}} U_{j'} < x\}$ for $i \in I(j)$ depend on pairwise disjoint sets of columns (by the pairwise support overlap assumption), so they are mutually independent, with $\Prob(E_i \mid U_j = x) = x^{t_i - 1}$. Hence
\[
  \Prob(j \text{ is a pivot}) = \int_0^1 \left(1 - \prod_{i \in I(j)} (1 - x^{t_i - 1})\right) dx.
\]
Let $y_1, \dots, y_s \in [0,1]$ consist of the failure probabilities $1 - x^{t_i - 1}$ for $i \in I(j)$, padded with $s - r_j$ copies of $1$. Applying the AM--GM inequality to $y_1^s, \dots, y_s^s$ yields
\[
  \prod_{i \in I(j)} (1 - x^{t_i - 1})
  = \prod_{k=1}^s y_k
  = \left(\prod_{k=1}^s y_k^s\right)^{1/s}
  \le \frac{1}{s} \sum_{k=1}^s y_k^s,
\]
and hence
\[
  1 - \prod_{i \in I(j)} (1 - x^{t_i - 1})
  \ge 1 - \frac{1}{s}\left[(s - r_j) + \sum_{i \in I(j)} (1 - x^{t_i - 1})^s\right]
  = \frac{1}{s} \sum_{i \in I(j)} \bigl[1 - (1 - x^{t_i - 1})^s\bigr].
\]
Integrating over $x \in [0,1]$ yields $\Prob(j \text{ is a pivot}) \ge \frac{1}{s}\sum_{i \in I(j)} f_{t_i}(s)$. Summing over all columns $j$ counts each row $i$ exactly $t_i$ times, giving
\[
  \rank_\F(B) \ge \sum_{i=1}^m \frac{t_i}{s} f_{t_i}(s) = \sum_{i=1}^m g_s(t_i).
\]

For~\eqref{eq:chord}, apply the same priority argument to the submatrix $B[\mathcal{R}_0, L]$. The row weights are unchanged (since $L$ contains all columns meeting $\mathcal{R}_0$), and every column $j \in L$ meets $r_j \in \{1, \dots, s\}$ rows of $\mathcal{R}_0$. Since $t_i \le t$ for $i \in \mathcal{R}_0$, we have $x^{t_i - 1} \ge x^{t - 1}$ for all $x \in [0,1]$, hence
\[
  \Prob(j \text{ is a pivot})
  \ge \int_0^1 \bigl[1 - (1 - x^{t-1})^{r_j}\bigr]\,dx = f_t(r_j).
\]
By Lemma~\ref{lem:fg}(b), $f_t$ is concave on $\{1, \dots, s\}$, so for every $r \in \{1, \dots, s\}$ it lies above the chord joining $(1, f_t(1)) = (1, 1/t)$ and $(s, f_t(s))$:
\[
  f_t(r) \ge C_{t,s}(r).
\]
(Here $f_t(1) = \int_0^1 x^{t-1}\,dx = 1/t$.) Summing over $j \in L$ and using the fact that $C_{t,s}$ is affine together with $\sum_{j \in L} r_j = J$ yields~\eqref{eq:chord}.
\end{proof}

\subsection{Induction on the number of columns}

\begin{lemma}[Block-triangular induction]\label{lem:ind}
Let $\mathcal{C}$ be the class of all square $N \times N$ matrices $A$ ($N \ge 0$) with entries in $\{-1,0,1\}$, $\det_\Q(A) \neq 0$, column weight at most $s$, and pairwise column-support overlap at most $1$. Fix $\alpha \in [0,1]$. Suppose that for every nonempty $A \in \mathcal{C}$, there exists a subset of rows $\mathcal{R}_0$ meeting $\ell \ge 1$ columns $L$ such that
\[
  \rank_\F(A[\mathcal{R}_0, L]) \ge \alpha \ell.
\]
Then $\rank_\F(A) \ge \alpha N$ for every $A \in \mathcal{C}$.
\end{lemma}

\begin{proof}
We induct on $N$. The base case $N = 0$ is trivial. For $N \ge 1$, pick $\mathcal{R}_0$ and $L$ with $\ell = |L| \ge 1$ and $\rank_\F(A[\mathcal{R}_0, L]) \ge \alpha \ell$. Let $L^c$ be the remaining $N - \ell$ columns. Because $L$ contains every column meeting $\mathcal{R}_0$, the submatrix $A[\mathcal{R}_0, L^c]$ is identically zero. Thus $A$ is block lower-triangular up to permutation,
\[
  A \sim \begin{pmatrix} A[\mathcal{R}_0, L] & 0 \\ A[\mathcal{R}_0^c, L] & A[\mathcal{R}_0^c, L^c] \end{pmatrix},
\]
where the diagonal blocks may be rectangular. Combining full-rank minors of the two diagonal blocks gives
\[
  \rank_\F(A) \ge \rank_\F(A[\mathcal{R}_0, L]) + \rank_\F(A[\mathcal{R}_0^c, L^c]).
\]
Since $A$ is nonsingular over $\Q$, the $N - \ell$ columns of $A[\mathcal{R}_0^c, L^c]$ are linearly independent over $\Q$. Extracting a nonsingular $(N - \ell) \times (N - \ell)$ submatrix $A'$ from $A[\mathcal{R}_0^c, L^c]$ yields $A' \in \mathcal{C}$ (row restriction preserves column weight, pairwise support overlap, and $\{-1,0,1\}$ entries). By the induction hypothesis, $\rank_\F(A[\mathcal{R}_0^c, L^c]) \ge \rank_\F(A') \ge \alpha (N - \ell)$. Adding $\alpha \ell$ completes the induction.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:F3}]
We exhibit the rows required by Lemma~\ref{lem:ind}. Every row and column
of $A$ is nonzero. First take $s=7$. A row of weight at most three works
alone, since its rank divided by the number of columns it meets is at least
$1/3$. Otherwise define $x$ and $y$ to be the proportions of rows of weight
four and of weight at least six, respectively. The remaining rows have
weight five.
\begin{enumerate}
\item If $x\ge3/5$, take the rows of weight four. They have
$J/\ell=4xN/\ell\ge12/5$ since $\ell\le N$.
\item If $x<3/5$ and $y<1/25$, take the rows of weights four and five.
Then $J/\ell\ge4(1-y)>96/25$.
\item If $x<3/5$ and $y\ge1/25$, take all rows. Then $\ell=N$, and
\eqref{eq:pivot-sum} divided by $N$ gives at least
\[
 g_7(5)+x\big(g_7(4)-g_7(5)\big)+y\big(g_7(6)-g_7(5)\big).
\]
By monotonicity this is bounded below by its value at $x=3/5$, $y=1/25$.
\end{enumerate}
In the first two cases apply \eqref{eq:chord}, whose right-hand side
per column is nondecreasing in $J/\ell$. The product formula in
Lemma~\ref{lem:fg} gives the following bounds per column met.
\begin{center}
\begin{tabular}{@{}clr@{}}
\toprule
Case & Expression & Value\\
\midrule
(a) & $C_{4,7}(12/5)$ & $138829/434720$\\
(b) & $C_{5,7}(96/25)$ & $11555183/36050625$\\
(c) & $(15g_7(4)+9g_7(5)+g_7(6))/25$ & $277149662323/872002131000$\\
\bottomrule
\end{tabular}
\end{center}
Each exceeds $1271/4000$ by cross multiplication. The argument applies
afresh to every smaller matrix in the induction, regardless of changes in
the row weights.

For $s=8$ take any row of weight at most two if available. It gives at
least $1/2$ per column met. Otherwise all rows together give at least
$g_8(3)=76627/291720$ per column. For $s=9,10$ take a singleton row if
there is one. Otherwise all rows give at least
$g_s(2)=2(1-1/(s+1))/s=2/(s+1)$. For $s\ge11$ the stated bound is
immediate.
\end{proof}

\section{Separation of the two sequences}\label{sec:F1}
We compare two efficiencies, measured in bits per available cycle
coordinate. The rank estimate caps the efficiency of elementary
abelian groups at $1-\alpha_{d+1}$. Kalai's formula supplies groups
whose efficiencies approach at least $L_d$. Both comparisons use
$R_n$ as denominator. This lets us use the same two sequences for the
two different vertex minima.

\begin{proof}[Proof of Theorem~\ref{thm:F1}]
Fix $d \ge 6$ and put $s = d+1 \ge 7$. Let $G_r = (\Z/2\Z)^r$ be the elementary abelian $2$-group of rank $r$. Consider any $n$-vertex, $d$-dimensional finite simplicial complex $X$ with $\Tor H_{d-1}(X;\Z) \cong G_r$. By Lemma~\ref{lem:snf}(b) with $p = 2$,
\[
  r = \rank_\Q(\partial_d) - \rank_{\F_2}(\partial_d).
\]
Retain a subset of $N = \rank_\Q(\partial_d)$ columns of the integer boundary matrix of $\partial_d$ that are linearly independent over $\Q$, forming a submatrix $M$. Note that $N \le R_n = \binom{n-1}{d}$, because the rank of $\partial_d$ is at most the dimension of the rational $(d-1)$-cycle space of the complete $(d-1)$-skeleton on $n$ vertices. Every column of $M$ corresponds to a $d$-simplex boundary, so it has entries in $\{-1,0,1\}$ and exactly $d+1 = s$ nonzero entries. Any two distinct $d$-simplices share at most one $(d-1)$-face, so the supports of any two distinct columns of $M$ intersect in at most one row. Moreover, removing columns can only decrease the mod-$2$ rank, so $\rank_{\F_2}(\partial_d) \ge \rank_{\F_2}(M)$. Applying Theorem~\ref{thm:F3} over $\F = \F_2$ gives $\rank_{\F_2}(M) \ge \alpha_{d+1} N$, and therefore
\begin{equation}\label{eq:elem2-bound}
  r \le (1 - \alpha_{d+1}) N \le (1 - \alpha_{d+1}) R_n.
\end{equation}
This holds both for unrestricted complexes ($n = T_d(G_r)$) and for rational $d$-trees ($n = T_d^*(G_r)$). Since $\log |G_r| = r$ and $R_n = \binom{n-1}{d} \sim n^d/d!$, it follows that for either $V = T_d$ or $V = T_d^*$,
\begin{equation}\label{eq:elem2-liminf}
  \liminf_{r \to \infty} \frac{V(G_r)}{(\log |G_r|)^{1/d}}
  \ge \left(\frac{d!}{1 - \alpha_{d+1}}\right)^{1/d}.
\end{equation}

On the other hand, by Lemma~\ref{lem:snf}(c), for each $n \ge d+1$ there exists a rational $d$-tree $X_n$ on $n$ vertices whose torsion group $H_n = \Tor H_{d-1}(X_n;\Z)$ satisfies $\log |H_n| = M_d(n)$. Clearly $T_d(H_n) \le T_d^*(H_n) \le n$. By Lemma~\ref{lem:kalai-lb}, $\liminf_{n \to \infty} \log |H_n|/R_n \ge L_d = \frac{1}{2}\log((d+1)/e) > 0$, which implies $|H_n| \to \infty$ and gives
\begin{equation}\label{eq:strong-limsup}
  \limsup_{n \to \infty} \frac{V(H_n)}{(\log |H_n|)^{1/d}}
  \le \limsup_{n \to \infty} \frac{n}{M_d(n)^{1/d}}
  \le \left(\frac{d!}{L_d}\right)^{1/d}.
\end{equation}

To separate~\eqref{eq:elem2-liminf} from~\eqref{eq:strong-limsup}, it suffices to verify the strict inequality
\begin{equation}\label{eq:gap}
  L_d = \frac{1}{2}\log\!\left(\frac{d+1}{e}\right) > 1 - \alpha_{d+1}
  \qquad\text{for every integer } d \ge 6.
\end{equation}
For $d = 6$ ($s = 7$), $2(1 - \alpha_7) = 2 \cdot \frac{2729}{4000} = \frac{2729}{2000}$. Using the tail bound on the exponential series,
\[
  e < e_+ := \sum_{j=0}^{11} \frac{1}{j!} + \frac{1}{12!}\sum_{m=0}^{\infty} \frac{1}{13^m}
  = \sum_{j=0}^{11} \frac{1}{j!} + \frac{13}{12 \cdot 12!} = \frac{2232105163}{821145600}.
\]
The inequality $L_6 > 1 - \alpha_7$ follows from the exact integer inequality
\begin{equation}\label{eq:d6-cert}
  \left(\frac{7}{e_+}\right)^{2000} > 2^{2729}.
\end{equation}

We give a short arithmetic certificate. Write $D=10^5$ and
$z=7/e_+$. The table gives lower bounds $z^{2^i}>2^{b_i}a_i/D$.
\begin{center}\small\setlength{\tabcolsep}{2.6pt}
\begin{tabular}{@{}r*{11}{r}@{}}
\toprule
$i$ &0&1&2&3&4&5&6&7&8&9&10\\
$b_i$ &1&2&5&10&21&43&87&174&349&698&1397\\
$a_i$ &128757&165783&137420&188842&178306&158965&126349&159640&127424&162368&131816\\
\bottomrule
\end{tabular}
\end{center}
The first column follows by cross multiplication. For each next column,
$b_{i+1}-2b_i$ is zero or one, and
$a_i^2\ge D\,a_{i+1}2^{b_{i+1}-2b_i}$. For $I=\{4,6,7,8,9,10\}$,
\[
 \sum_{i\in I}2^i=2000,\quad \sum_{i\in I}b_i=2726,\quad
 \prod_{i\in I}a_i=9808425313174185586173917265920>8D^6.
\]
This proves \eqref{eq:d6-cert}. The difference $L_6-2729/4000$ is
approximately $0.00007994$.

For $d=7,8,9$ we have $2(1-\alpha_{d+1})\le3/2,8/5,5/3$,
respectively. Since $e<e_+<11/4$, it suffices to check
\[
 32^2>2^3\,11^2,\qquad 36^5>2^8\,11^5,\qquad 40^3>2^5\,11^3.
\]
For $d\ge10$, $(d+1)/e\ge11/e>4$. This completes \eqref{eq:gap}.
Combining~\eqref{eq:elem2-liminf}, \eqref{eq:strong-limsup}, and~\eqref{eq:gap} yields
\[
  \liminf_{|G|\to\infty} \frac{V(G)}{(\log|G|)^{1/d}}
  \le \left(\frac{d!}{L_d}\right)^{1/d}
  < \left(\frac{d!}{1-\alpha_{d+1}}\right)^{1/d}
  \le \limsup_{|G|\to\infty} \frac{V(G)}{(\log|G|)^{1/d}},
\]
completing the proof for both $V = T_d$ and $V = T_d^*$.
\end{proof}

\section{Limits along direct powers}\label{sec:F2}
We use R\"odl's packing theorem~\cite{Rodl1985}, in the form stated
in \cite[Theorem~1]{FHKS}. For fixed $w>d\ge2$, one can choose
$w$-subsets of an $m$-set covering each $d$-subset at most once and
all but $o(m^d)$ of them at least once, as $m\to\infty$. For $w=d$
take every $d$-subset. A proof of the form needed here is included below.
\begin{proof}[Proof of Proposition~\ref{prop:F2}]
We first describe the common-root packing construction. Fix a rational $d$-tree $K$ on $v$ vertices with a distinguished root vertex $0$ and $v-1$ nonroot vertices. Let $n - 1$ be large, and take a packing $\mathcal{P}$ of $(v-1)$-element subsets of $[n]\setminus\{0\}$ in which no $d$-subset is covered twice, covering $(1 - o(1))\binom{n-1}{d} = (1-o(1))R_n$ of all $d$-subsets. On each block $S \in \mathcal{P}$, place a copy of $K$ on $\{0\} \cup S$ sharing the common root $0$. Complete the $(d-1)$-skeleton on $[n]$, and add the root $d$-faces $\{0\} \cup \sigma$ for every $d$-subset $\sigma \subseteq [n]\setminus\{0\}$ not covered by any block in $\mathcal{P}$.

In root coordinates (as in Section~\ref{sec:prelim}), the resulting boundary matrix decomposes as a direct sum of the root-coordinate matrices of the copies of $K$ (since each nonroot $d$-simplex inside $\{0\} \cup S$ sees only $d$-subsets inside $S$, and blocks overlap in fewer than $d$ vertices), together with identity columns for all uncovered $d$-subsets. Consequently we obtain both properties below.
\begin{itemize}
  \item the resulting complex $X$ is a rational $d$-tree on $n$ vertices, and
  \item $\widetilde{H}_{d-1}(X;\Z) \cong \widetilde{H}_{d-1}(K;\Z)^{\oplus |\mathcal{P}|}$.
\end{itemize}

\medskip
\noindent\textbf{Proof of (a).}
By Lemma~\ref{lem:kalai-lb}, $\mu_d = \sup_{v \ge d+1} M_d(v)/R_v$ satisfies $L_d \le \mu_d \le \frac{1}{2}\log(d+1) < \infty$. Clearly $\limsup_{n\to\infty} M_d(n)/R_n \le \mu_d$. Conversely, for any fixed $v \ge d+1$, let $K$ be a rational $d$-tree on $v$ vertices attaining $\log |\widetilde{H}_{d-1}(K;\Z)| = M_d(v)$ (Lemma~\ref{lem:snf}(c)). Applying the packing construction above yields
\[
  \frac{M_d(n)}{R_n} \ge \frac{|\mathcal{P}|\, M_d(v)}{R_n} = (1 - o(1))\frac{M_d(v)}{R_v}
\]
as $n \to \infty$ (since $|\mathcal{P}| = (1 - o(1)) R_n / R_v$). Taking $\liminf_{n\to\infty}$ and then taking the supremum over all $v \ge d+1$ gives $\lim_{n\to\infty} M_d(n)/R_n = \mu_d$.

\medskip
\noindent\textbf{Proof of (b).}

Fix $H\ne0$ and $V=T_d$ or $T_d^*$. Both minima are finite by
Section~\ref{sec:prelim}. The inequalities
$r\log|H|\le M_d(V(H^r))\le\mu_d R_{V(H^r)}$ imply that $V(H^r)\to\infty$
and $0<\gamma_V(H)\le\mu_d$. Now $R_n\le n^d/d!$ gives
\[
  \liminf_{r \to \infty} \frac{V(H^r)}{(r\log|H|)^{1/d}} \ge \left(\frac{d!}{\gamma_V(H)}\right)^{1/d}.
\]
For the upper bound, fix any $r_0 \ge 1$ and let $v = V(H^{r_0})$, realized by a $d$-dimensional complex $K_0$ on $v$ vertices. It is a rational $d$-tree if $V = T_d^*$. For $V = T_d$, we first complete its $(d-1)$-skeleton without altering $\Tor H_{d-1}$, so that all copies can share the full lower skeleton on $[n]$ and the resulting block-diagonal root-coordinate matrix preserves $\Tor H_{d-1}$ as a direct sum even when $\beta_{d-1}(K_0) > 0$.

For every $r\ge1$ divide $r-1$ by $r_0$, writing
\[
 r=a r_0+t,\qquad 1\le t\le r_0.
\]
This keeps a nonempty last block even at multiples of $r_0$.
Choose once and for all witnesses for $H^t$ in this finite range,
completing their lower skeleta in the unrestricted case. Let $w$
be the largest number of nonroot vertices among these witnesses.

Fix $\varepsilon>0$. On
$m_a=\lceil(1+\varepsilon)(d!\,aR_v)^{1/d}\rceil$ nonroot vertices
the packing theorem supplies at least $a$ blocks of size $v-1$
for all large $a$, since the available number divided by $a$ tends
to $(1+\varepsilon)^d$. Use $a$ of them for copies of $K_0$ and put
the last witness on fresh vertices with the same root. The last
block may have a different size. All nonroot $d$-subsets belong
to at most one block. Complete the skeleton and insert root faces
on the uncovered coordinates. Permuting rows and columns gives
\[
  M(K_0)^{\oplus a}\oplus M(K_t)\oplus I
\]
in root coordinates, with $K_t$ the final witness. Taking the
torsion of the cokernel gives $H^{ar_0+t}$ even when a block has
free homology. In the tree case every summand is square of full
rational rank, as required. Hence $V(H^r)\le1+m_a+w$ and
\[
 \limsup_{r\to\infty}\frac{V(H^r)}{(r\log|H|)^{1/d}}
 \le (1+\varepsilon)\left(\frac{d!\,R_v}{r_0\log|H|}\right)^{1/d}.
\]
First let $\varepsilon$ decrease to zero. Taking the infimum over
$r_0$ now gives the matching bound by the definition of $\gamma_V$.
\end{proof}

\subsection{The lower limit over all groups}
For either minimum $V$, in every dimension $d\ge2$ we have
\begin{equation}\label{envelope}
 \liminf_{|G|\to\infty}\frac{V(G)}{(\log|G|)^{1/d}}
 =\left(\frac{d!}{\mu_d}\right)^{1/d}
 =\inf_{H\ne0}\lim_{r\to\infty}
       \frac{V(H^r)}{(r\log|H|)^{1/d}} .
\end{equation}
Indeed $\log|G|\le\mu_d R_{V(G)}\le\mu_d V(G)^d/d!$ gives the
first lower bound. The unrestricted lower limit cannot exceed any
power limit. Finally choose a rational tree on $v$ vertices attaining
$M_d(v)>0$ and let $H$ be its group. Then $V(H)\le v$, so
$\gamma_V(H)\ge\log|H|/R_{V(H)}\ge M_d(v)/R_v$. Taking the supremum
over such $v$ gives $\sup_{H\ne0}\gamma_V(H)=\mu_d$ for both minima.
Part (b) proves the last equality and closes the chain of inequalities.
The same near-maximizing tree works for the two minima.

\begin{corollary}
For every $d\ge6$ there is a fixed finite abelian group $H$ such that
for both minima the normalized limit along $H^r$ is strictly smaller
than the one along $(\Z/2\Z)^r$.
\end{corollary}
\begin{proof}
Choose a maximizing rational tree on $v$ vertices with
$M_d(v)/R_v>1-\alpha_{d+1}$ by \eqref{eq:Ld} and \eqref{eq:gap}.
For its group $H$, the $r=1$ term gives
$\gamma_V(H)\ge M_d(v)/R_v$. For $\Z/2\Z$, \eqref{eq:elem2-bound}
gives $\gamma_V(\Z/2\Z)\le1-\alpha_{d+1}$. Apply Proposition~\ref{prop:F2}.
\end{proof}

\subsection{The packing step}
Here are details of the classical random selection argument for the
packing theorem. Regard the $M=\binom md$ subsets of size $d$ as vertices
and each $w$-set as an edge of size $b=\binom wd$. For $w>d$, every degree
is $D_0=\binom{m-d}{w-d}\to\infty$ and each pair lies in at most
$\binom{m-d-1}{w-d-1}=o(D_0)$ edges. We seek a matching covering at
least $(1-\varepsilon)M$ vertices for any fixed $0<\varepsilon<1$.

Fix a small $0<\eta<1$. At round $i$, set
$D_i=D_0\exp(-(b-1)i\eta)$. Independently mark each remaining edge with
probability $\eta/D_i$. Keep the marked edges meeting no other marked
edge, and delete all vertices touched by any mark. Continue with the
induced hypergraph. For a fixed number of rounds the following estimates
hold with probability tending to one. At the start of round $i$ there
are $(e^{-i\eta}+o(1))M$ vertices, and all but $o(M)$ of them have degree
$(1+o(1))D_i$.

To verify the induction, condition on any sequence of current hypergraphs
with these properties. Maximum degree is still at most $D_0=O(D_i)$,
and pair degrees are $o(D_i)$. Call vertices satisfying the degree estimate
typical, taking the relative error uniform outside the exceptional set.
For any fixed number $j$ of distinct typical vertices the number of incident
edges in their union is $(j+o(1))D_i$, by the pair bound. Thus their joint
survival probability is $e^{-j\eta}+o(1)$ uniformly. Taking $j=1,2$
and computing the variance proves the vertex count by Chebyshev's inequality.

Only $o(MD_i)$ incidences belong to edges meeting an exceptional vertex.
Consequently all but $o(M)$ typical vertices $v$ have only $o(D_i)$
such edges, by averaging (use the square root of the vanishing relative
error as cutoff). Conditional on survival of such a $v$, each incident
all-typical edge survives with probability $e^{-(b-1)\eta}+o(1)$ by the
joint estimate. Two such edges meeting only at $v$ have conditional
joint probability $e^{-2(b-1)\eta}+o(1)$. Of the ordered incident pairs,
only $o(D_i^2)$ meet elsewhere, since each edge has at most $b-1$ other
vertices and the pair degrees are $o(D_i)$. The surviving degree therefore
has conditional mean $D_{i+1}+o(D_i)$ and variance $o(D_i^2)$.
Chebyshev followed by Markov's inequality on the number of exceptions
proves the assertion for round $i+1$. The errors can tend to zero here
by taking cutoffs larger than the square roots of the normalized variances,
for example their fourth roots plus $1/D_i^{1/4}$.

Finally, the number of deleted vertices lost to collisions is at most
$2b$ times the number of intersecting marked pairs. Conditional on the
current hypergraph the expected number lost is at most
\[
  2b(\eta/D_i)^2\sum_v\binom{\deg(v)}2
  \le (b+o(1))\eta^2 M
\]
under the degree estimates. Exceptional histories contribute $o(M)$ to
the unconditional expectation because at most $M$ vertices can be lost.
Take $t=\lceil\eta^{-1}\ln(4/\varepsilon)\rceil$ rounds and choose $\eta$
so small that $bt\eta^2<\varepsilon/4$. The expected number left uncovered,
including survivors, is then less than $\varepsilon M$ for large $m$.
A matching as required exists.

\section*{Formal statements and provenance}
This revision of \href{https://hexagonmath.org/2612.08097v1}{Hexagon 2612.08097v1} uses the \href{https://github.com/taecoshida/lean-proofs/tree/8d1852c504878a0e2e5295384e2ead429bdfee87}{Lean source snapshot \texttt{8d1852c50487}}.
The sparse rank bound is in \texttt{fixed}. The ordered Kalai
identity and both nonconvergence statements are in \texttt{kalai}.
The extremal reduction, packing theorem and first packing limit
are in \texttt{extrema}, \texttt{nibble} and \texttt{assembly}.
In \texttt{powers}, \texttt{packing\_limits\_b} handles both minima
and \texttt{separated\_limits} gives one group witnessing a strict
gap for both. The expression \eqref{envelope} is a deduction here.
We make no claim of a separate formal declaration for it.
Run the scripts named after these directories under
\texttt{verification} with Lean 4.37.1.

GPT and Gemini systems assisted with research, checks and drafting.
The initial review used the original arguments and shared the model
family of the research. The revision and formal proofs used AI
assistance. The arithmetic certificates above are included for
direct inspection. No human peer review is claimed.

\end{document}